\documentclass[12pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,left=34mm,right=34mm,top=34mm,bottom=36mm,headheight=16pt]{geometry}
\usepackage{microtype,xcolor,fancyhdr,booktabs}
\definecolor{ink}{RGB}{25,53,77}
\definecolor{links}{RGB}{0,86,103}
\usepackage[colorlinks=true,linkcolor=links,citecolor=links,urlcolor=links,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Centralizers of iterates and the permutation of connected components},pdfauthor={},pdfsubject={Differentiable dynamics and generic centralizers}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{lem}[thm]{Lemma}
\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\Q}{\mathbb Q}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Diff}{\operatorname{Diff}}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\Per}{\operatorname{Per}}

\newcommand{\Sym}{\mathfrak S}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\Comm}{\operatorname{Comm}}

\newcommand{\cyc}[1]{\langle #1\rangle}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Centralizers of iterates and the\\[4pt]permutation of connected components\par}
\end{center}
\begin{abstract}
We answer the Density of Diffeomorphisms with Trivial Centralizer problem in the negative when compact manifolds may be disconnected. Near the identity on two disjoint spheres, no diffeomorphism commutes only with its iterates. The connected higher-dimensional problem at higher regularity remains open in general. On any closed manifold of dimension at least two we compute, simultaneously for every positive integer $m$, the bi-Lipschitz centralizer of the $m$th power of a $C^1$-generic diffeomorphism. For each component cycle of length $\ell$ the corresponding factor is the wreath product of the integers by the symmetric group of degree $\gcd(m,\ell)$. In particular on a connected manifold every such centralizer consists of powers of the original map. The proof adapts the distortion and large derivative theorems of Bonatti, Crovisier and Wilkinson to commutation at a fixed time step. We determine the commensurator, recover the component cycle lengths from the centralizers and classify roots of all iterates up to conjugacy.
\end{abstract}
\begingroup
\small\setcounter{tocdepth}{1}
\makeatletter
\renewcommand*\l@section[2]{\vskip 3pt\@dottedtocline{1}{0pt}{2.2em}{#1}{#2}}
\makeatother
\tableofcontents
\endgroup
\clearpage
\section{The density question}
A diffeomorphism $T$ always commutes with its iterates, including the inverse iterates. Can one make these the only symmetries by an arbitrarily small perturbation? Smale asked this in Problem 12 of \cite{smale}, following his discussion of the centralizer problem in \cite{smale91}. The formulation listed as \textbf{ProofAtlas problem 337}, \emph{Density of Diffeomorphisms with Trivial Centralizer}, on 1 January 2027 \cite{atlas} quantifies over every compact manifold and each $r\ge1$. It specifies no connectedness assumption.

We use the convention that a manifold may have several connected components. Throughout, $M$ is nonempty, smooth, compact and without boundary, of pure dimension $d>0$. Write
\[
 Z_r(T)=\{H\in\Diff^r(M):HT=TH\},\qquad
 \cyc T=\{T^j:j\in\Z\}.
\]
Here $r$ is a positive integer or $\infty$, with the usual $C^r$ topology. A trivial centralizer means $Z_r(T)=\cyc T$. The counterexample also works for nonintegral H\"older regularity above one. We use integer regularities for the assertions about topological groups.

\begin{thm}[The obstruction]\label{obstruction}
If the permutation induced by $T$ on the components has at least two cycles, then $Z_r(T)\ne\cyc T$. Such a $T$ has an open neighborhood on which the same inequality holds. In particular the identity on $S^2\sqcup S^2$ cannot be approximated by diffeomorphisms with trivial centralizer.
\end{thm}

\begin{proof}
There are finitely many components since they form an open cover of $M$. The induced permutation is locally constant even for uniform convergence, as is seen by evaluating the image of one point per component. For a cycle $C$ let $M_C$ be the union of its components. Define $T_C$ to equal $T$ on $M_C$ and the identity elsewhere. Each $T_C$ commutes with $T$. If the restrictions to all $k$ cycles have infinite order, the $T_C$ generate a copy of $\Z^k$, as one sees by restriction to each $M_C$. This excludes cyclicity for $k\ge2$.

Suppose instead that the restriction $S$ to some $M_C$ has finite order. Select an orbit of largest cardinality $b$ and a small coordinate ball $U$ about one of its points such that
\[
                U, SU,\ldots,S^{b-1}U
\]
are disjoint. Every point in $U$ has least period at least $b$ and hence exactly $b$. In particular $S^b|_U=\id$. Choose a nonzero smooth vector field compactly supported in $U$ and let $\phi_t$ be its flow. On $S^jU$ use $S^j\phi_t S^{-j}$, and use the identity off these balls. The pieces glue in class $C^r$ by compact support, and the last transition back to $U$ is consistent by the identity for $S^b$. The resulting diffeomorphism commutes with $T$. Distinct small times give distinct maps, by evaluating at a point where the field is nonzero. This centralizer is uncountable.
\end{proof}

Theorem~\ref{obstruction} answers the universal question under the convention stated here. The main theorem of Bonatti, Crovisier and Wilkinson \cite{bcw} explicitly treats a \emph{connected} manifold. The classical approximation problem in connected higher-dimensional dynamics for $r>1$ survives the example. One-dimensional results already indicate why connectivity is a natural convention in the history of this question \cite{kopell,smale}. In particular, no conclusion here rules out approximation on $S^2$.

The counterexample suggests a further question even on connected manifolds. If $T$ has trivial centralizer, does $T^m$ acquire any commuting maps other than powers of $T$? Observe that for $m>1$ and $T$ of infinite order we have
\[
              \cyc{T^m}\ \subsetneq\ \cyc T\ \subseteq\ Z_r(T^m).
\]
Thus a genericity theorem for trivial centralizers cannot be applied directly to the iterate. We compute the last group in the $C^1$-generic setting, including the disconnected case.

\subsection{Statement of the classification}
Choose smooth Riemannian metrics on the components. Rescale to make each diameter less than one and put distance one between different components. This gives a compact metric space. The group $\Lip(M)$ of bi-Lipschitz homeomorphisms is independent of the choices, since there are finitely many components. Write $Z_{\Lip}(T)$ for the centralizer in this group. For $s\ge1$ put
\[
                  W_s=\Z^s\rtimes\Sym_s ,
\]
where $\Sym_s$ permutes the coordinates. In particular $W_1=\Z$. We call a property generic in a Baire space if it holds on a residual set, i.e.\ a set containing a countable intersection of open dense sets.

\begin{thm}[Centralizers at every time step]\label{power}
Suppose $d\ge2$. There is a residual subset of $\Diff^1(M)$ with the following properties. Let $T$ belong to this subset and let $\ell_1,\ldots,\ell_k$ be its component cycle lengths, with repetitions. For every $m\ge1$ put
\[
           g_i=\gcd(m,\ell_i),\qquad q_i=m/g_i.
\]
Then
\begin{equation}\label{formula}
       Z_{\Lip}(T^m)=Z_1(T^m)
                  \ \simeq\ \prod_{i=1}^k W_{g_i}.
\end{equation}
In factor $i$ the element $T^m$ corresponds to translation by $(q_i,\ldots,q_i)$. The individual translations of length one on the $g_i$ coordinates are given by $T^{g_i}$ on the respective cycles of $T^m$, extended by the identity elsewhere. The symmetric groups permute those cycles through fixed conjugacies. If a bi-Lipschitz map conjugates $T^a$ to $T^b$ for nonzero integers $a,b$, then $a=b$.
\end{thm}

For a connected $M$ the theorem gives the single equality
\[
                    Z_{\Lip}(T^m)=\cyc T
                    \qquad (m\ne0).
\]
For $m=1$ this is the theorem of Bonatti, Crovisier and Wilkinson \cite[Thm.~1]{bcw}. Their two main perturbation results supply the analytic input for all $m$. We rework the argument from these inputs, tracking three effects of replacing time one by time $m$. A periodic orbit can split, a commuting map controls derivatives directly only at multiples of $m$, and a local expression as a power propagates initially along only part of each orbit.

The formula for $m=1$ on disconnected manifolds reads
\[
                     Z_1(T)=\prod_C\cyc{T_C}\simeq\Z^k.
\]
We will give a separate proof of this case even in dimension one. The pointwise obstruction of Theorem~\ref{obstruction} uses no perturbation theorem, and the reduction of the single-cycle case to connected dynamics is exact at every integer regularity.

\subsection{Further consequences}
The groups in \eqref{formula} form a directed family under divisibility of the time step. Their union is the bi-Lipschitz commensurator of $\cyc T$. It is already reached at $m=\lcm_i\ell_i$. The sequence of virtual ranks of the groups in \eqref{formula} determines the multiset of cycle lengths, despite the absence of component labels in an abstract group. We also determine when the obvious root $T^{m/n}$ of $T^m$ is unique and count the conjugacy classes of all roots. Even a single transitive permutation of the components can produce infinitely many distinct roots of a higher iterate.

\section{Relation to the literature}
\subsection{Triviality and genericity}
Kopell's work on commuting diffeomorphisms \cite{kopell} and Togawa's treatment of symmetries and $C^1$ centralizers \cite{tog1,tog2} are early sources for the rigidity of a local commuting germ. A recurring tool is to compare derivatives along orbits whose relative position is preserved by the symmetry. In higher dimensions the stable manifold of a periodic point provides a place to make such a comparison. Palis and Yoccoz studied rigidity and Anosov centralizers in \cite{py1,py2}. For hyperbolic systems see also Fisher \cite{fisher}, and for partially hyperbolic examples see Burslem \cite{burslem}. These settings supply additional dynamical structures. We will use generic perturbations in the full space of diffeomorphisms.

The distinction between density, residuality and open density is important here. Bonatti, Crovisier and Wilkinson announced the generic triviality theorem in \cite{announce} and proved it in \cite{bcw}. In their conservative work \cite{cons}, a dense stable manifold and distortion along that manifold play a decisive role. The general proof in \cite{bcw} also controls symmetries in wandering regions. In contrast, Bonatti, Crovisier, Vago and Wilkinson \cite{bcvw} constructed open sets with dense subsets of maps having large centralizers. A residual classification makes no claim of persistence on an open set. We will see directly how local density phenomena on a component transfer to maps permuting several copies of it.

The corresponding problem for flows has its own prescribed subgroup, the time maps, and a different notion of how large the centralizer can be \cite{bfh}. Even for a single map the choice of ambient group matters. A bi-Lipschitz conclusion excludes symmetries with much less regularity than $C^1$, but leaves arbitrary homeomorphisms outside the statement. Our use of compact sets of bi-Lipschitz maps follows \cite[\S2.5]{bcw}. The compactness step is one reason to prove more than a differentiable centralizer assertion.

\subsection{Wreath products and powers}
When $M$ consists of $\ell$ copies of a connected manifold $Y$, its diffeomorphism group is a wreath product of $\Diff^r(Y)$ by $\Sym_\ell$. The reduction of a permutation cycle to a conjugacy class of products goes back to Specht and Ore \cite{specht,ore}. Ore's Theorem 8 and the modern treatment of Bernhardt, Niemeyer, Rober and Wollenhaupt \cite{bnrw} cover the algebraic centralizer calculation for much more general base groups. We include that calculation in return-map coordinates because the topological behavior of the return map and the precise location of $T^m$ in the group both matter here. No novelty is claimed for the abstract wreath product construction.

The union of automorphism groups of positive powers has been studied in symbolic dynamics under the name stabilized automorphism group, for example by Hartman, Kra and Schmieding \cite{hks}. In our category finite component permutations can be responsible for the entire difference between the group for one time step and that union. The finite bound on the time step at which the union stabilizes is a conclusion of the differentiable argument.

The arithmetic of roots also has a permutation-theoretic part. A power of one cycle splits into equally long cycles. Here one must also distribute an integral exponent over each new cycle. Even a formal permutation root can fail this extra divisibility condition. We give the calculation directly so that the distinctions among existence, uniqueness and conjugacy of roots are explicit.

\section{Returns, conjugacies and density}\label{returns}
Fix a realizable permutation $\sigma$ of the connected components of $M$. The set $\mathcal U_\sigma$ of maps inducing it is open and closed in $\Diff^r(M)$. Enumerate the cycles by $1\le i\le k$. On cycle $i$ of length $\ell_i$, choose a reference component $Y_i$ and number the components in cyclic order from zero. For $T\in\mathcal U_\sigma$ the return is
\[
                 F_i=T^{\ell_i}|_{Y_i}.
\]
Identify the $j$th component with $Y_i$ by $T^j|_{Y_i}$. In these coordinates the action on the cycle has the form
\begin{equation}\label{normal}
   R_\ell(F)(x,j)=
   \begin{cases}
       (x,j+1) & 0\le j<\ell-1,\\
       (Fx,0) & j=\ell-1.
   \end{cases}
\end{equation}
The coordinates depend on $T$. This dependence is continuous in each $C^r$ topology used here, by continuity of composition and inversion on compact manifolds \cite{hirsch}.

\begin{lem}[Return coordinates]\label{openmap}
The map
\[
     \mathcal R\colon\mathcal U_\sigma\longrightarrow
                    \prod_{i=1}^k \Diff^r(Y_i),
         \qquad T\longmapsto(F_1,\ldots,F_k)
\]
is continuous, open and onto. In fact it is a product projection in suitable coordinates.
\end{lem}
\begin{proof}
On a single cycle write $T$ as a list of arrows $t_0,\ldots,t_{\ell-1}$ between successive components. Every choice of the arrows gives a diffeomorphism. Keep the first $\ell-1$ arrows and replace the last by $F=t_{\ell-1}\cdots t_0$. The inverse formula
\[
             t_{\ell-1}=F(t_{\ell-2}\cdots t_0)^{-1}
\]
is continuous, including the empty product convention for $\ell=1$. Taking the product over all cycles gives the claim.
\end{proof}

A continuous open surjection pulls back an open dense set to an open dense set. It therefore pulls back residual sets to residual sets. It also detects density exactly for arbitrary subsets of its target. We will use these facts rather than assuming that an arbitrary power map has category-preserving properties.

\subsection{The group on one cycle}
For the following two calculations one can use either $\Diff^r$ or the bi-Lipschitz group, consistently throughout the calculation. Write $Z(F)$ for the centralizer in the chosen category. The diffeomorphisms defining the coordinates in \eqref{normal} are bi-Lipschitz when $r\ge1$. Let $R=R_\ell(F)$.

\begin{prop}\label{onecycle}
There is a natural presentation
\[
             Z(R)\simeq
      \bigl(Z(F)\times\Z\bigr)/\cyc{(F^{-1},\ell)} .
\]
The image of $(\id,1)$ is $R$. In particular $Z(R)=\cyc R$ exactly when $Z(F)=\cyc F$.
\end{prop}
\begin{proof}
Write $\widehat h$ for the map acting by the same $h$ on each copy of $Y$. The map $\widehat h$ commutes with $R$ if $h\in Z(F)$. Every symmetry of $R$ induces a rotation on the components, since the image of the first component determines the permutation. After multiplying by an appropriate power of $R$ the symmetry fixes every component. The arrows with identity coordinate maps in \eqref{normal} force this symmetry to be $\widehat h$, and the last arrow forces $hF=Fh$.

The homomorphism $(h,n)\mapsto\widehat h R^n$ is consequently onto. To be in the kernel one needs $\ell\mid n$, and $R^\ell=\widehat F$ then gives $h=F^{-n/\ell}$. This proves the presentation. A power of $R$ fixing the first component is a multiple-of-$\ell$ power, so that the diagonal subgroup meets $\cyc R$ in exactly the diagonal copy of $\cyc F$. This proves both directions of the last assertion.
\end{proof}

The quotient in this formula need not split as a direct product with the rotation group. For example, for $Z(F)=\cyc F\simeq\Z$ the group upstairs on the cycle is infinite cyclic even for $\ell>1$. The projection to the rotation group has no section in that case.

\subsection{Exchanging distinct cycles}
Two systems $R_\ell(F)$ and $R_b(G)$ on single cycles admit a conjugacy in the chosen category exactly when $\ell=b$ and the returns $F,G$ are conjugate. A conjugacy induces a bijection of the two component cycles. After composing with a rotation realized by the target dynamics it sends the reference component to the reference component. Its restriction conjugates the returns. Conversely, transporting a conjugacy on the first component along the arrows extends it to the whole cycle. The return equation makes the last arrow consistent.

Group the cycles of $T$ into classes $\mathcal A$ with equal length and conjugate returns. Choose one model system $R_A$ for each class $A\in\mathcal A$ and conjugacies from it to all the cycles of the class. The whole centralizer is
\begin{equation}\label{whole}
        Z(T)\simeq \prod_{A\in\mathcal A}
          \left(Z(R_A)^{|A|}\rtimes\Sym_{|A|}\right).
\end{equation}
Indeed a symmetry permutes cycles within each class. Using the chosen conjugacies, every such permutation is realized by a symmetry, compatibly with composition. The kernel consists of independent symmetries of the cycles. Conjugation by the permutations permutes these factors, which gives \eqref{whole}. Changes in the choice of model identifications conjugate this description. The group itself is intrinsic.

\begin{cor}[Exact reduction of approximation]\label{reduction}
Let $\mathcal T_r(M)$ be the set of $T$ with $Z_r(T)=\cyc T$. Within a single-cycle stratum its closure is precisely the inverse image of $\overline{\mathcal T_r(Y_1)}$ under the return map. On every other stratum the closure is empty.
\end{cor}
\begin{proof}
On a single cycle use Proposition~\ref{onecycle} and the fact that for an open continuous map the inverse image of a closure equals the closure of the inverse image. Indeed every neighborhood upstairs maps to a neighborhood downstairs. For all other strata use Theorem~\ref{obstruction} and openness of the stratum.
\end{proof}

If $M$ has two nondiffeomorphic components, transitivity on components is impossible. No map in $\Diff^r(M)$ then has trivial centralizer. Conversely a single cycle exists if all components are diffeomorphic. On such a stratum the connected approximation question occurs with no change of regularity and no additional root condition.

For a different application, suppose $\mathcal V\subset\Diff^1(Y)$ is an open set on which maps with uncountable centralizer are dense, as in \cite{bcvw}. Pull back $\mathcal V$ using the return on any cycle with reference component $Y$. Every map in the resulting open set can be approximated by one with uncountable centralizer. In fact the diagonal copy of the return centralizer injects into the centralizer of the cycle and extends by the identity elsewhere. This argument applies also to single-cycle strata.

\section{Periodic orbit data at several time steps}\label{marks}
We give a criterion preventing an exchange of two systems even after distinct nonzero powers have been taken. The criterion will serve a second purpose on a connected manifold, where a single periodic orbit can split into several orbits of an iterate.

For a periodic orbit $P$ of $f$ with least period $b$ put
\begin{equation}\label{weight}
        \chi_f(P)=\frac{1}{b}\log|\det Df^b(x)|,\qquad x\in P.
\end{equation}
The return derivatives at different points are conjugate. The determinant has the same value for every choice of smooth volume density. In a formula involving a nonreturn time we compute absolute Jacobians using the fixed Riemannian density.

\begin{lem}[A volume comparison]\label{lipvolume}
Let $f,g$ be $C^1$ diffeomorphisms on closed manifolds of the same dimension $d$. Suppose a $K$-bi-Lipschitz map $h$ conjugates $f^a$ to $g^b$, where $a,b$ are nonzero integers and $K\ge1$. Then for each $x$ and $n\in\Z$,
\[
 \left|\log|\det Df^{an}(x)|
       -\log|\det Dg^{bn}(hx)|\right|\le2d\log K.
\]
For a periodic $x$ on $P$, the point $hx$ belongs to a periodic orbit $Q$ of $g$, and
\begin{equation}\label{resonance}
                         a\chi_f(P)=b\chi_g(Q).
\end{equation}
\end{lem}
\begin{proof}
For any Borel set $U$ its image under $h$ has volume between $K^{-d}$ and $K^d$ times its volume, by the Hausdorff measure description of Riemannian volume \cite{federer}. Compare the volume ratios
\[
 \frac{\operatorname{vol}(f^{an}U)}{\operatorname{vol}(U)}
 \quad\text{and}\quad
 \frac{\operatorname{vol}(g^{bn}hU)}{\operatorname{vol}(hU)}
       =\frac{\operatorname{vol}(hf^{an}U)}{\operatorname{vol}(hU)} .
\]
They differ by a factor in $[K^{-2d},K^{2d}]$. For balls $U$ shrinking to $x$ the two ratios tend to the indicated absolute Jacobians by change of variables and continuity, since $hU$ shrinks to $hx$. This avoids any differentiability requirement on $h$ at the particular point. Periodicity transfers to $hx$ by conjugacy of the powers. Take positive $n$ through common multiples of the periods for $f$ and $g$, divide by $n$ and let $n$ tend to infinity.
\end{proof}

\begin{lem}[Separation of periodic orbits]\label{genericmarks}
For a residual set of tuples $(f_1,\ldots,f_k)$ in $\prod_i\Diff^1(Y_i)$ the following hold.
\begin{enumerate}
\item Each map has at least one periodic orbit, all its periodic orbits are hyperbolic, and their union is dense in its nonwandering set.
\item All the numbers \eqref{weight} are nonzero. No two belonging to different orbits are rational multiples of one another. Here the index of the map is part of the orbit label.
\end{enumerate}
\end{lem}
\begin{proof}
The first assertion uses Kupka--Smale hyperbolicity and the generic density theorem following from Pugh's closing lemma \cite{lectures,pugh,bcw}. Each nonwandering set is nonempty on a nonempty compact manifold, for instance by taking a forward accumulation point. We detail the perturbation for the second assertion.

Fix $B\ge1$. On each component require that all orbits of period at most $B$ be hyperbolic. This is dense by the first assertion and open by the following argument. The fixed point set of each power through $B$ is compact, and all its points are isolated since the derivative of that power has no eigenvalue one there. The set is therefore finite. Every such fixed point persists uniquely in a small neighborhood under $C^1$ perturbation by the implicit function theorem, or the local contraction proof of that theorem. On the remaining compact set the displacement by the power is uniformly bounded below. No new orbit of the specified periods can thus appear nearby. The least periods are preserved by keeping distinct points of each orbit in disjoint neighborhoods.

In this open set require additionally that all the indicated numbers be nonzero and that equalities $a\chi(P)=b\chi(Q)$ between distinct labels be excluded for $1\le |a|,|b|\le B$. The extra conditions are open by continuity and finiteness. To get density, choose one point per short orbit, with disjoint small coordinate balls excluding all other short orbit points of that system. Postcompose the map in each ball by a diffeomorphism fixing its center and having derivative $sI$ there for $s>0$ close to one. In coordinates one can use $x\mapsto x+(s-1)\eta(x)x$, with a smooth bump $\eta$ equal to one near zero. This is a diffeomorphism for sufficiently small $|s-1|$ by the uniform Lipschitz bound on the correction and equality with the identity off the ball. The orbit points are unchanged. The number for the selected orbit of period $p$ changes by $d\log(s)/p$. The parameters are independent, so the excluded equalities amount to finitely many proper affine hyperplanes in the logarithms. All restrictions can be achieved arbitrarily close to the original tuple. Intersect over $B$.
\end{proof}

\begin{cor}\label{nopower}
For a tuple as in Lemma~\ref{genericmarks}, a bi-Lipschitz conjugacy $h f_i^a h^{-1}= f_j^b$ for nonzero $a,b$ implies $i=j$, $a=b$, and $h$ preserves each whole $f_i$-periodic orbit setwise.
\end{cor}
\begin{proof}
Apply \eqref{resonance} to each periodic orbit. The distinct labels and nonzero weights force the same label and the same exponent. There is at least one such orbit.
\end{proof}

The corollary is weaker than saying that a symmetry acts as one rotation on each periodic orbit. Indeed commutation with a power alone would allow different rotations on different pieces of the split orbit. Establishing a single exponent on the entire manifold requires information away from periodic points.

\subsection{The classification at time one}
The basic $C^1$ consequence now needs only the main connected theorem of \cite{bcw}. By Lemma~\ref{openmap}, generic tuples of returns satisfy Lemma~\ref{genericmarks} and have cyclic differentiable centralizers generated by the returns. Each return has infinite order since it has a hyperbolic periodic orbit in positive dimension. By Corollary~\ref{nopower} no two distinct cycles can be exchanged. Equations \eqref{normal} and \eqref{whole} give
\[
                       Z_1(T)=\prod_C\cyc{T_C}
\]
on a residual set of the stratum. There are only finitely many open and closed strata, so the conclusion holds generically in $\Diff^1(M)$. This includes dimension one. In particular the closure in Corollary~\ref{reduction} for $r=1$ consists of the entire union of the single-cycle strata.

\section{The connected case at all time steps}\label{connected}
Let $Y$ be a connected closed manifold of dimension $d\ge2$. We prove the following strengthening of the time-one classification from the perturbation theorems in \cite{bcw}.

\begin{thm}\label{allsteps}
On a residual subset of $\Diff^1(Y)$ one has
\[
                 \bigcup_{m\ge1}Z_{\Lip}(f^m)=\cyc f.
\]
\end{thm}

We first prove this equality on a dense set. Category will enter again in Section~\ref{compactness}. We separate these steps because uniform large derivatives, an ingredient of the dense construction, need not persist on a residual set \cite[Appendix]{bcw}.

\subsection{The perturbation input}
Use $\Omega(f)$ for the nonwandering set, the set of points each of whose neighborhoods meets a positive iterate of itself. Write $\Per(f)$ for the set of periodic points, without closure. For a hyperbolic periodic orbit $P$ the stable manifold of the orbit is
\[
     W^s(P)=\{x\in Y\mid\operatorname{dist}(f^n x,P)\longrightarrow0\}.
\]
It is the union over $p\in P$ of the stable manifolds $W^s(p)$ for $f^{|P|}$, each with its immersed manifold topology. We use the stable manifold theorem in the usual form of \cite{hps}. In particular a sufficiently small local stable disk contains every point whose forward iterates for the return remain in a sufficiently small neighborhood of the fixed point and converge to it. The global stable manifold is the union of inverse iterates of such disks, and each compact subset in the intrinsic topology enters a local disk uniformly.

For the entire manifold or for one of these stable manifolds, denote by $J_E(f^n,x)$ the absolute Jacobian in the corresponding tangent spaces, with the induced Riemannian densities. The letter $E$ will indicate the ambient manifold or the stable manifold of an orbit, as appropriate. The Jacobian uses the dimension of $E$ throughout.

\begin{prop}[Dense input from Bonatti, Crovisier and Wilkinson]\label{input}
There is a dense subset of $\Diff^1(Y)$ whose elements satisfy the following conditions.
\begin{enumerate}
\item The periodic orbits have the properties of Lemma~\ref{genericmarks} for one map.
\item Every connected component $O$ of $\operatorname{int}\Omega(f)$ contains a periodic point $p$ with $O\subset\overline{W^s(p)}$.
\item On $U=Y\setminus\Omega(f)$ there is a dense subset $X$ such that if $x\in X$ and $y\in U$ is outside the full $f$-orbit of $x$, then
\begin{equation}\label{ud}
 \sup_{n\ge1}\big|\log J_E(f^n,x)-\log J_E(f^n,y)\big|=\infty
\end{equation}
with $E=Y$. The same statement holds on each $W^s(P)$ with positive stable dimension, taking $E=W^s(P)$ and using intrinsic density.
\item For every $A>0$ there is $N(A)$ such that for every $n\ge N(A)$ and $x\notin\Per(f)$ some $j\in\Z$ satisfies
\begin{equation}\label{ld}
 \max\big\{\|Df^n(f^jx)\|,\,
               \|Df^{-n}(f^{j+n}x)\|\big\}>A .
\end{equation}
\end{enumerate}
\end{prop}
\begin{proof}
We specify how to include the periodic orbit requirement in the dense construction of \cite[\S\S2.1--2.3, Cor.~1]{bcw}. Start with the intersection of three residual sets. Use Lemma~\ref{genericmarks} for the periodic data, the stable manifold density result of Bonatti and Crovisier \cite{bc} in the form recalled in \cite[\S2.1]{bcw} for the second property, and Theorem A of \cite{bcw} for the two unbounded distortion properties in the third. Apply Theorem B of \cite{bcw}. It gives arbitrarily close maps with large derivatives on nonperiodic orbits, retaining both distortion properties. It also gives a topological conjugacy matching the derivatives along corresponding periodic orbits up to linear conjugacy.

The matching preserves least periods and the determinants of return derivatives. Topological conjugacy preserves the nonwandering set, the closure of the periodic set and the global stable sets as sets in $Y$. Hence the first two properties survive. This gives the stated dense set. The construction includes the determinant restrictions \emph{before} the large derivative perturbation. Density alone would not permit imposing them by intersecting the output with another residual set.
\end{proof}

\subsection{What commutation at one step implies}
Fix $f$ satisfying Proposition~\ref{input}, fix $m\ge1$, and suppose
\[
                  h f^m=f^m h,\qquad
                  h\in\Lip(Y).
\]
Take $K\ge1$ to be a common Lipschitz bound for $h$ and $h^{-1}$. Corollary~\ref{nopower} for the one-map tuple implies that $h$ preserves every whole periodic orbit. Hence $h$ preserves $\overline{\Per(f)}=\Omega(f)$ and its complement. This conclusion avoids identifying $\Omega(f^m)$ with $\Omega(f)$ for arbitrary diffeomorphisms.

\begin{lem}\label{stablehomeo}
For a periodic point $p$ the map $h$ carries $W^s(p)$ onto $W^s(hp)$ and is a homeomorphism for the intrinsic topologies. In the intrinsic length metrics on these manifolds it is $K$-bi-Lipschitz.
\end{lem}
\begin{proof}
Let $b$ be the period of $p$ and put $A=f^{mb}$. The stable manifolds for $f^b$ and its $m$th power at $p$ agree, since convergence along the multiples of $m$ implies convergence along the finitely many residue classes by continuity of $f^b$. The same holds at $hp$, which has the same $f$-period. Commutation with $A$ gives equality of the sets.

To see continuity in the stable topology, take a small local stable disk at $hp$. Choose an ambient neighborhood $V$ of $hp$ so small that a forward $A$-orbit staying in $V$ and converging to $hp$ starts in this disk. Choose a local stable neighborhood of $p$ whose forward iterates remain in $h^{-1}V$. This is possible by contraction on a sufficiently small stable disk. The map $h$ on this neighborhood has image in the embedded local disk at $hp$ and is continuous into that disk. Every other point of $W^s(p)$ has a forward $A$-iterate in this neighborhood. Using $h=A^{-j}hA^j$ there gives intrinsic continuity everywhere. Apply the same reasoning to the inverse.

An intrinsically continuous rectifiable path in the stable manifold has the same length computed along the immersed path in $Y$. This follows locally from the induced metric in embedded patches, then globally by subdividing the compact parameter interval. Its image under $h$ is intrinsically continuous and has length at most $K$ times the original length by the ambient Lipschitz bound. Taking infima over paths and repeating for $h^{-1}$ proves the assertion.
\end{proof}

\begin{lem}[Distortion at intermediate times]\label{bounded}
In the setting of \eqref{ud}, if $y=hx$ then the supremum on the left is finite. In particular, at every point of the dense sets in the third part of Proposition~\ref{input}, $h$ sends the point into its own $f$-orbit.
\end{lem}
\begin{proof}
Put $e=\dim E$ and take
\[
         B=\max(1,\sup_Y\|Df\|,\sup_Y\|Df^{-1}\|).
\]
For $n$ a multiple of $m$ the proof of Lemma~\ref{lipvolume} gives an upper bound $2e\log K$ on the logarithmic difference. In the stable case apply that volume argument to small intrinsic balls, using Lemma~\ref{stablehomeo}. The balls may move between components of $W^s(P)$ under $f^n$, with the corresponding metric on each. Compactness of the whole immersed manifold was never needed for the ratio argument.

For $n=jm+t$, $0\le t<m$, the two additional logarithmic Jacobians are each bounded in absolute value by $et\log B$. This holds also on any stable tangent space because all singular values on a subspace are between $B^{-1}$ and $B$ for a single step. The uniform bound
\[
                  2e\log K+2e(m-1)\log B
\]
contradicts \eqref{ud} whenever $x$ is in the specified dense set and $hx$ is outside its orbit.
\end{proof}

\subsection{From dense orbit information to local equalities}
We seek open sets on which $h$ agrees with a \emph{fixed} power of $f$. Agreement at a dense set of points, with an unbounded exponent possibly depending on the point, would not suffice for a derivative comparison. We treat wandering regions and stable manifolds separately.

\begin{lem}\label{wandering}
There is a relatively open dense subset of $Y\setminus\Omega(f)$ covered by open sets on each of which $h$ is a fixed power of $f$.
\end{lem}
\begin{proof}
For $x$ in the wandering dense set of Proposition~\ref{input} write $hx=f^a x$ by Lemma~\ref{bounded}. Take a wandering neighborhood $V$ of $x$, so its distinct integer translates are disjoint. There is a smaller open neighborhood $U\subset V$ with $hU\subset f^a V$. At any point $y$ of the same dense set in $U$, the relation $hy=f^b y$ forces $b=a$ by disjointness. By continuity $h=f^a$ on all of $U$. The union of these neighborhoods is dense in the wandering set.
\end{proof}

The proof only asserts density of this open union. For an arbitrary wandering point without a known expression for its image, disjointness alone need not control which translates enter a neighborhood of that image.

\begin{lem}\label{stablepower}
On every connected component of $W^s(p)\setminus\{p\}$ the map $h$ is a fixed integer power of $f$.
\end{lem}
\begin{proof}
If the stable dimension is zero there is nothing to prove. On the punctured stable manifold of the whole orbit $P$, intrinsic compact sets $C,D$ disjoint from $P$ satisfy
\[
              \#\{j\in\Z:f^j C\cap D\ne\varnothing\}<\infty .
\]
For positive times this follows from uniform convergence toward $P$ on $C$ and separation of $D$ from $P$. For negative times interchange the compact sets. Uniform convergence follows by covering $C$ by finitely many inverse iterates of contracting local stable disks and accounting for the finitely many phases of the periodic orbit.

Take a point $x$ of the punctured stable manifold. Choose a relatively compact intrinsic neighborhood of $x$ with closure $C$ disjoint from the orbit. By Lemma~\ref{stablehomeo}, $D=hC$ is also compact and disjoint from it. Only finitely many powers can agree with $h$ anywhere on $C$. By Lemma~\ref{bounded} the closed equality sets for those powers cover a dense subset of the neighborhood and hence the whole neighborhood. No punctured stable point is periodic, so the equality sets are disjoint. A finite disjoint closed cover consists of relatively open sets as well. This makes the exponent locally constant. It is therefore constant on each connected component.
\end{proof}

\begin{lem}\label{openpowers}
There is a dense open subset of $Y$ covered by open sets on each of which $h$ is a fixed power of $f$.
\end{lem}
\begin{proof}
It remains to handle any connected component $O$ of $\operatorname{int}\Omega(f)$, itself open. Let $p$ be as in Proposition~\ref{input}. Its stable manifold has positive dimension since its closure contains $O$. As an immersed copy of Euclidean space it has at most two components after puncture. By Lemma~\ref{stablepower} at most two powers of $f$ agree with $h$ on these respective pieces. The union of the corresponding closed equality sets contains $O$ by density. The union of their interiors is dense in $O$ because the boundary of a closed set has empty interior. This deals also with a one-dimensional stable manifold in a manifold of larger dimension.

The union of the wandering set and $\operatorname{int}\Omega(f)$ is dense since the boundary of $\Omega(f)$ is nowhere dense. Combine with Lemma~\ref{wandering}.
\end{proof}

\subsection{A uniform bound for the local exponents}
For $a\in\Z$ let
\[
                  U_a=\operatorname{int}\{x:hx=f^a x\}.
\]
By commutation with $f^m$ this set is invariant under both $f^m$ and $f^{-m}$. A map equal to the differentiable map $f^a$ on an open set gives the derivative estimates
\begin{equation}\label{derivatives}
   \|Df^a(y)\|\le K,\qquad \|Df^{-a}(f^ay)\|\le K
                      \qquad(y\in U_a).
\end{equation}
For the second inequality use the inverse on $h(U_a)$. This step uses the Lipschitz constants only, including when $h$ itself has no global derivative.

\begin{lem}\label{uniform}
There is $N$ such that $U_a$ is empty for $|a|\ge N$.
\end{lem}
\begin{proof}
Suppose $U_a\ne\varnothing$. It contains a nonperiodic point $x$, since each period has only finitely many points and $U_a$ is open in a positive-dimensional manifold. For any $j\in\Z$ write $j=tm+r$, $0\le r<m$, and $y=f^{tm}x$. Thus $y\in U_a$, and
\[
      Df^a(f^jx)=Df^r(f^ay)\,Df^a(y)\,(Df^r(y))^{-1}.
\]
Taking inverses as well, \eqref{derivatives} gives on the entire orbit
\[
 \max\{\|Df^a(f^jx)\|,\|Df^{-a}(f^{j+a}x)\|\}
                              \le K B^{2(m-1)} .
\]
This includes both signs of $a$. For negative $a$ interchange the two terms and shift the index by $a$. The bound contradicts \eqref{ld} for $|a|\ge N(K B^{2(m-1)})$. The resulting $N$ is independent of $a$ and of the chosen open set.
\end{proof}

\begin{prop}\label{denseconclusion}
Every $f$ in Proposition~\ref{input} satisfies $Z_{\Lip}(f^m)=\cyc f$ for all $m\ge1$.
\end{prop}
\begin{proof}
By Lemmas~\ref{openpowers} and \ref{uniform} the finite collection of closed sets
\[
                  \{x:hx=f^a x\},\quad |a|<N,
\]
covers a dense set and hence all of $Y$. Remove the finite set of periodic points of least period at most $2N$. The remaining space is connected, since paths in a connected manifold of dimension at least two can avoid finitely many points by detours in small coordinate balls. The restricted closed sets are pairwise disjoint. Only one can be nonempty, so one power of $f$ agrees with $h$ throughout the remaining space. Continuity gives equality on $Y$. The choices of $m$ and $h$ were arbitrary.
\end{proof}

\section{Passing to a residual set}\label{compactness}
We give the compactness argument in detail. Taking residual sets in the space of the iterates would give no control over where the power maps take generic $f$. Instead the varying parameter below is always the original diffeomorphism.

For an integer $K\ge1$ let $\mathcal L_K$ consist of the $K$-bi-Lipschitz homeomorphisms of $Y$ with the uniform metric. This is compact. Indeed Arzel\`a--Ascoli gives a uniformly converging subsequence from any sequence. The two distance inequalities pass to the limit, giving injectivity. For surjectivity take a convergent subsequence of preimages of any given target point. For $m,K\ge1$ let
\[
        \mathcal Z_{m,K}(f)=Z_{\Lip}(f^m)\cap\mathcal L_K.
\]
This is a nonempty compact subset of $\mathcal L_K$, containing the identity. Its graph in $\Diff^1(Y)\times\mathcal L_K$ is closed by continuity of finite iterates and composition. In particular for each closed subset $D\subseteq\mathcal L_K$ the hitting set
\[
        \{f\mid\mathcal Z_{m,K}(f)\cap D\ne\varnothing\}
\]
is closed, by compactness of $D$.

\begin{lem}\label{usc}
There is a residual subset $\mathcal C$ of $\Diff^1(Y)$ such that for $f\in\mathcal C$, every $m,K\ge1$, every $h\in\mathcal Z_{m,K}(f)$ and every sequence $f_j\to f$ in $C^1$, there exist $h_j\in\mathcal Z_{m,K}(f_j)$ tending uniformly to $h$.
\end{lem}
\begin{proof}
For each $K$ choose countably many closed balls in $\mathcal L_K$ with centers in a countable dense set and positive rational radii. Their interiors form a basis, with arbitrarily small diameter around every point. Remove the boundaries of the closed hitting sets for all these balls and all $m,K$. The complement is residual. At a point $f$ of that complement every ball containing $h$ is hit throughout a neighborhood of $f$. Hence the distance from $h$ to $\mathcal Z_{m,K}(f_j)$ tends to zero, and one may pick closest points.
\end{proof}

The second ingredient is a local bound on exponents of Lipschitz iterates. It uses a single periodic orbit. In contrast to Lemma~\ref{uniform}, it concerns powers as globally defined maps, without a varying collection of open sets.

\begin{lem}\label{exponents}
Suppose $f$ has a hyperbolic periodic point. For each $K\ge1$ there are a neighborhood $\mathcal V$ of $f$ in $\Diff^1(Y)$ and $A<\infty$ such that
\[
                  g\in\mathcal V,\quad g^a\in\mathcal L_K
                       \quad\Longrightarrow\quad |a|\le A .
\]
\end{lem}
\begin{proof}
Continue the periodic point of period $b$ to $p_g$ for all $g$ nearby. Some eigenvalue of $Df^b$ there has modulus different from one. By continuity of spectral radius, after shrinking the neighborhood there are a sign $\epsilon\in\{1,-1\}$ and $\rho>1$ such that $Dg^{\epsilon b}(p_g)$ has spectral radius at least $\rho$. The $b$th power of $g^{\epsilon|a|}$ has Lipschitz constant at most $K^b$ under the stated hypothesis. Its derivative at $p_g$ has norm at least $\rho^{|a|}$. Thus $|a|\le b\log K/\log\rho$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{allsteps}]
Take $f\in\mathcal C$ satisfying Lemma~\ref{genericmarks}. For $h\in Z_{\Lip}(f^m)$ take $K$ large enough that $h\in\mathcal L_K$. Choose $f_j\to f$ from Proposition~\ref{input}. From Lemma~\ref{usc} obtain $h_j\to h$ uniformly with $h_j\in\mathcal Z_{m,K}(f_j)$. Proposition~\ref{denseconclusion} gives $h_j=f_j^{a_j}$ for some integers $a_j$. Lemma~\ref{exponents} bounds the exponents eventually. On a constant-exponent subsequence we have $h=f^a$ by continuity. This works for every $m$ at each of the specified $f$, proving the result.
\end{proof}

The hyperbolic periodic point also implies that $\cyc f$ is discrete in the $C^1$ topology, since a convergent sequence of diffeomorphisms with diffeomorphic limit has uniformly bounded Lipschitz constants in both directions. The same argument shows that among its elements only finitely many can belong to any given $\mathcal L_K$. Uniform convergence alone does not provide such a derivative bound.

\section{The centralizers on several components}\label{several}
Choose the stratum of the desired component permutation and suppose $d\ge2$. By Lemma~\ref{openmap} there is a residual set of $T$ in the stratum for which the tuple of returns satisfies Lemma~\ref{genericmarks} and each return satisfies Theorem~\ref{allsteps}. In this section and all subsequent sections, $T$ is any map with these properties. No additional intersections over time steps will be needed.

\subsection{A symmetry cannot cross between original cycles}
Suppose $H$ is bi-Lipschitz and
\begin{equation}\label{commenseqn}
                   H T^a H^{-1}=T^b,\qquad a,b\in\Z\setminus\{0\}.
\end{equation}
Let $L=\lcm(\ell_1,\ldots,\ell_k)$. On raising the two sides to the $L$th power the resulting actions both fix every component. If $H$ maps a component in original cycle $i$ to one in cycle $j$, in the coordinates of \eqref{normal} its restriction $h$ satisfies
\[
              h F_i^{aL/\ell_i} h^{-1}= F_j^{bL/\ell_j}.
\]
By Corollary~\ref{nopower} we have $i=j$ and $a=b$. Thus $H$ preserves each union $M_C$ of an original cycle. This comparison works even if two different original cycles split into cycles of the same length for the chosen powers. In particular, distinct original cycles of identical lengths still have separate symmetry groups.

\subsection{One original cycle}
Suppress the index $i$. In a cycle of length $\ell$ write
\[
          g=\gcd(m,\ell),\qquad h=\ell/g,\qquad q=m/g.
\]
The permutation of $T^m$ is addition of $m$ modulo $\ell$. It has $g$ orbits, the residue classes modulo $g$, each containing $h$ components. Let $V_j$ be the union of components in class $j$, $0\le j<g$. On $V_j$ put
\[
                  S_j=T^g|_{V_j},\qquad
                  R_j=T^m|_{V_j}=S_j^q .
\]
Both $S_j$ and $R_j$ permute the components of $V_j$ transitively since $\gcd(q,h)=1$. Choose the component with index $j$ as reference. Under the identification with the original reference component, their returns are
\[
                     S_j^h=F,\qquad R_j^h=F^q
\]
on that component. The maps $T^j:V_0\to V_j$ conjugate the $S$ systems and hence the $R$ systems simultaneously.

\begin{lem}\label{cyclegenerator}
The bi-Lipschitz centralizer of $R_j$ on $V_j$ is the infinite cyclic group generated by $S_j$.
\end{lem}
\begin{proof}
A commuter permutes the components of $V_j$ by a rotation in the cyclic ordering for $R_j$. The same group of rotations is generated by the permutation of $S_j$. Multiply by a power of $S_j$ to arrange that the reference component is preserved. On it the restriction commutes with $F^q$, and therefore equals $F^u$ by Theorem~\ref{allsteps}. This is the restriction of $S_j^{hu}$. Agreement on one component implies agreement on the whole $R_j$-cycle by commutation. Undo the preliminary power of $S_j$. Infinite order follows from that of $F$.
\end{proof}

The generator in this lemma advances by $g$ in the original numbering of the components. A generator defined simply as one step of $T^m$ could miss a subgroup of index $q$. This distinction controls the root count below.

\begin{proof}[Proof of Theorem~\ref{power}]
The equation \eqref{commenseqn} already gave the statement about conjugacy and excluded motion between original cycles. Within one cycle all $g$ subsystems $R_j$ are conjugate by the identifications $T^j$ above. Apply \eqref{whole} with Lemma~\ref{cyclegenerator}. Each of the $g$ independent translations is a power of $S_j$, and the induced action of permutations on the translations is ordinary coordinate permutation. This gives $W_g$. The time-$m$ map translates every coordinate by $q$.

All translations and permutation lifts are given on each component by restrictions of integer powers of $T$. These pieces have class $C^1$ and glue on the disjoint open components. Thus all bi-Lipschitz commuters found here belong to $Z_1(T^m)$. The reverse inclusion is automatic by compactness. The residual sets chosen separately on the finitely many open and closed strata give a residual subset of $\Diff^1(M)$.
\end{proof}

\subsection{A description without choices of conjugacy}
For one original cycle identify the component indices with $\Z/\ell\Z$. If $H\in Z_{\Lip}(T^m)$ then there are integers $b_j$ for which
\begin{equation}\label{offset}
               Hx=T^{b_j}x\quad (x\text{ in component }j).
\end{equation}
These integers are unique. Indeed if two powers agree on an entire component, their difference is a multiple of $\ell$ and the corresponding power of the return is the identity. Every return has infinite order. Commutation with $T^m$ gives $b_{j+m}=b_j$, or equivalently periodicity modulo $g$. The necessary and sufficient additional requirement is that
\[
                       j\longmapsto j+b_j\pmod g
\]
be a permutation of $\Z/g\Z$. Within a single residue class the action on component labels modulo $\ell$ is translation by a constant, hence bijective onto a whole residue class. Permutation of the residue classes is therefore exactly global bijectivity. Conversely such integers define a $C^1$ diffeomorphism by \eqref{offset}, commuting with $T^m$ by periodicity.

This description also gives an explicit dictionary for the group law. Write $\sigma(j)$ for the representative in $\{0,\ldots,g-1\}$ of $j+b_j$ modulo $g$, and set
\[
                    z_j=\frac{j+b_j-\sigma(j)}{g}.
\]
For $0\le j<g$ a point of $V_j$ can be written uniquely as $T^j y$ with $y\in V_0$. Its image is
\[
              H(T^j y)=T^{\sigma(j)} S_0^{z_j}y .
\]
Thus the wreath product coordinates are a permutation and an integer attached to each \emph{source} label. The composition of two maps with data $(z,\sigma)$ and $(w,\tau)$, the latter applied first, has exponent $w_j+z_{\tau(j)}$ at $j$ and permutation $\sigma\tau$. This convention is isomorphic to the standard semidirect product using target labels. The data for $T^m$ are $(q,\ldots,q)$ and the identity permutation.

\begin{ex}\label{six}
Let $\ell=6$ and $m=4$. Here $g=2$, $h=3$, $q=2$. The original components split into even and odd classes. A commuting map consists of independent even translations on the two classes or a pair of odd translations interchanging them. In the latter case taking $b_0=1$ and $b_1=-1$ gives a nontrivial involution. Taking $b_0=b_1=1$ instead gives $T$, which has infinite order and induces the same permutation of the classes. The square of the latter map advances each class by a single unit in its own cyclic generator.
\end{ex}

\section{Commensuration and the lengths of the cycles}\label{profile}
For an infinite cyclic subgroup $\cyc T$ of a group $G$, its commensurator is the set of $H\in G$ such that $\cyc T\cap H\cyc T H^{-1}$ has finite index in both cyclic groups. This is equivalent to the existence of nonzero integers $a,b$ in \eqref{commenseqn}. For the remainder of the paper take $G=\Lip(M)$ unless specified otherwise. Write $C_m=Z_{\Lip}(T^m)$.

\begin{thm}\label{commens}
The following groups agree.
\[
       \Comm_G(\cyc T)=\bigcup_{m\ge1} C_m
               = C_L\simeq\prod_i W_{\ell_i}.
\]
The normalizer of $\cyc T$ is $C_1$. For positive $a,b$ one has
\begin{align}
    C_a\cap C_b &= C_{\gcd(a,b)},\label{int}\\
    C_a\subseteq C_b
           &\quad\Longleftrightarrow\quad
             \gcd(a,L)\mid\gcd(b,L).\label{poset}
\end{align}
In particular $L$ is the smallest positive step whose centralizer contains all the others.
\end{thm}
\begin{proof}
Theorem~\ref{power} gives $a=b$ for every commensuration, proving the first equality. Equation \eqref{offset} on each cycle describes all elements of $C_m$ as integer translations on individual components. Every such map commutes with $T^L$, since $T^L$ fixes each component. The formula for $C_L$ follows. A normalizer of $\cyc T$ must send $T$ to $T$ or $T^{-1}$, and the latter is excluded. Equation \eqref{int} holds in any group by B\'ezout's identity.

For inclusion, suppose first that $\gcd(a,\ell_i)\mid\gcd(b,\ell_i)$ for every $i$. An exponent list constant on residues modulo the former divisor is constant on residues modulo the latter, giving $C_a\subseteq C_b$ by \eqref{offset}. Conversely if $g=\gcd(a,\ell_i)$ fails to divide $b$ for some cycle $i$, take a map acting as $T^g$ on the residue class zero modulo $g$ in this cycle and as the identity elsewhere. It lies in $C_a$ and its exponent list fails to be invariant under translation by $b$. Uniqueness of the list excludes it from $C_b$. Finally
\[
                 \lcm_i\gcd(a,\ell_i)=\gcd(a,L)
\]
by prime valuations. This converts the simultaneous divisibility conditions into \eqref{poset}.
\end{proof}

The distinct embedded subgroups $C_m$ thus form the divisor poset of $L$. Equality as embedded groups is stronger information than equality of their abstract isomorphism classes. For instance with original lengths two and three, $C_2$ has virtual rank three whereas $C_3$ has virtual rank four. The rank only records the sum of the contributions. Below we describe precisely the information retained by the sequence of these sums.

\subsection{The center and torsion}
The translation subgroup of $W_s$ is free abelian of finite index. Its centralizer within $W_s$ is itself, since the permutation action on the coordinate vectors is faithful. Its intersection with the center consists of constant vectors, and these commute with every permutation. This proves
\[
          Z(C_m)=\prod_{i=1}^k \cyc{T_{C_i}^{g_i}}\simeq\Z^k,
\]
where $Z$ denotes the center of an abstract group and $C_i$ in the subscript of $T$ denotes an original component cycle. In particular $Z(C_L)$ has one independent generator per original cycle, regardless of how many individual components have become available for translation.

\begin{prop}\label{finite}
Every finite subgroup of $C_m$ is conjugate by a translation into the standard product of symmetric groups $\prod_i\Sym_{g_i}$. The greatest possible order of a finite subgroup is $\prod_i g_i!$.
\end{prop}
\begin{proof}
It suffices to treat one projection to $W_s$. For each element $H$ write $\sigma_H$ and $z_j(H)$ in the source convention above. If $H$ fixes a label $j$ under its permutation and has finite order then $z_j(H)=0$ by iteration. On each orbit of labels under the finite subgroup choose a base label $j_0$. Define $a_j=z_{j_0}(H)$ for any element sending $j_0$ to $j$. This is well defined because the quotient of two such elements fixes $j_0$ and has zero exponent there. The composition rule gives
\[
                  z_j(H)=a_{\sigma_H(j)}-a_j .
\]
Conjugating by the inverse of the translation vector $a$ removes all exponents. Perform the construction independently on each projection. The order bound and attainment follow.
\end{proof}

\subsection{Recovery by divisor inversion}
The virtual rank of a virtually free abelian group is the rank of any finite-index free abelian subgroup. Two such subgroups have a common finite-index subgroup, so the number is independent of the choice. Let $r(m)$ be the virtual rank of $C_m$. Then
\begin{equation}\label{ranks}
                  r(m)=\sum_{i=1}^k\gcd(m,\ell_i).
\end{equation}
In particular $r(1)=k$ and $\max_m r(m)=\sum_i\ell_i$, the number $s$ of connected components.

\begin{thm}\label{reconstruction}
The sequence $r(m)$ determines the lengths of all original component cycles with multiplicity. Given the number $s$ of components, the first $s$ ranks suffice. The least positive period of the infinite rank sequence is $L$.
\end{thm}
\begin{proof}
Write $u_j$ for the multiplicity of length $j$ and $v_e$ for the number of cycles of length divisible by $e$. Let $\varphi$ and $\mu$ denote Euler's totient and the M\"obius function. From $\sum_{e\mid n}\varphi(e)=n$ and \eqref{ranks} we obtain
\[
                 r(m)=\sum_{e\mid m}\varphi(e)v_e .
\]
The totient identity follows by counting residues of each additive order modulo $n$. M\"obius inversion gives
\begin{equation}\label{recover}
        v_e=\frac1{\varphi(e)}\sum_{a\mid e}\mu(e/a)r(a),
        \qquad
        u_j=\sum_{b\le s/j}\mu(b)v_{jb}.
\end{equation}
For the second identity substitute $v_{jb}=\sum_{t\le s/(jb)}u_{jbt}$ and collect coefficients using $\sum_{b\mid n}\mu(b)=\mathbf 1_{n=1}$. Both inversions therefore require ranks only through $s$. Without a prescribed $s$ one may use the maximum of the sequence. Finally $L$ is a period by \eqref{ranks} and $r(m)=s$ exactly when $L\mid m$. Any positive period $p$ gives $r(L+p)=s$, forcing $L\mid p$.
\end{proof}

\begin{ex}
For lengths $2,3,3$ the ranks at $1,\ldots,8$ are
\[
                          3,\ 4,\ 7,\ 4,\ 3,\ 8,\ 3,\ 4 .
\]
The first three equations give $v_1=3$, $v_2=1$, $v_3=2$. Already $2v_2+3v_3=8$ accounts for all components if the divisible cycles are distinct. The inversion checks this last point without an assumption, since $v_6=(8-7-4+3)/2=0$. All $v_e$ for $e\ge4$ vanish. Hence $u_2=1$, $u_3=2$, and $u_1=0$.
\end{ex}

\section{Roots of all iterates}\label{roots}
Fix positive integers $n,m$. Consider the equation
\begin{equation}\label{root}
                           H^n=T^m
\end{equation}
in bi-Lipschitz homeomorphisms. Every solution commutes with $T^m$ and is thus a $C^1$ diffeomorphism. Conjugacy of solutions will always refer to conjugacy in $\Lip(M)$. If $A H A^{-1}=H'$ and both $H,H'$ solve \eqref{root}, taking $n$th powers gives $A\in C_m$. Conversely every element of $C_m$ conjugates solutions to solutions. Thus the natural equivalence relation on solutions is exactly conjugacy inside $C_m$.

For integers $g,q\ge1$ define the finite set
\[
             \mathcal D(n,q)=\{s\ge1:s\mid n,\ n\mid qs\}
\]
and the integer
\[
       P(g;n,q)=[x^g]\prod_{s\in\mathcal D(n,q)}(1-x^s)^{-1}.
\]
The coefficient counts unordered partitions of $g$ into allowed parts, by expanding each geometric series. Let $p(n)$ denote the smallest prime divisor of $n$ when $n>1$.

\begin{thm}\label{rootsclass}
Use $g_i,q_i$ from Theorem~\ref{power}.
\begin{enumerate}
\item A solution exists exactly when $n\mid m$.
\item The number of conjugacy classes of solutions equals
\[
                      \prod_{i=1}^k P(g_i;n,q_i).
\]
\item Suppose $n>1$ and $n\mid m$. The solution is unique exactly when $g_i<p(n)$ for every $i$. In that case it is $T^{m/n}$. Otherwise the set of solutions is countably infinite.
\end{enumerate}
\end{thm}

\begin{proof}
Consider first a single factor $W_g$ of $C_m$, in which the target is the constant vector $q$ with trivial permutation. Write a prospective root in source coordinates $(z,\sigma)$. On a cycle $B$ of $\sigma$ of length $s$, the $n$th power can have trivial permutation only if $s\mid n$. In that case each coordinate of the power belonging to $B$ is
\[
                       \frac{n}{s}\sum_{j\in B}z_j .
\]
Thus the necessary and sufficient requirements on the cycle are
\begin{equation}\label{partsum}
             s\in\mathcal D(n,q),\qquad
             \sum_{j\in B}z_j=\frac{qs}{n}.
\end{equation}
Every allowed sum can be realized by assigning it to one chosen label and assigning zero to the rest. Summing over the cycles gives
\[
                   n\sum_{j=1}^g z_j=qg=m.
\]
This implies $n\mid m$. Sufficiency globally follows from the solution $T^{m/n}$.

Conjugation by a translation vector $a$ replaces $z_j$ by
\[
                       z_j+a_{\sigma(j)}-a_j.
\]
The possible changes are exactly the vectors whose sum around each cycle is zero. To see this, choose the value of $a$ at one label and solve successively for its values along the cycle. The zero sum is precisely consistency on returning to the starting label. Hence \eqref{partsum} leaves one translation-conjugacy class for a fixed permutation. The permutation subgroup acts by relabelling, so conjugacy classes for the full group are in bijection with the partitions counted by $P(g;n,q)$. No distinct original factors may be exchanged by a conjugator, by Theorem~\ref{power}. This proves the product formula.

For the uniqueness assertion put $u=n/\gcd(n,q)$, so $\mathcal D(n,q)$ is precisely the set of divisors of $n$ divisible by $u$. Since $n\mid qg$, one has $u\mid g$. If $g<p(n)$ then necessarily $u=1$ and every allowed cycle appearing on $g$ letters has length one. Each exponent is forced. If $g\ge p(n)$ and $u>1$, partition $g$ into parts $u$. If $g\ge p(n)$ and $u=1$, take one part $p(n)$ and the remaining parts of size one. Both constructions supply a nontrivial permutation cycle. The prescribed sum on that cycle has infinitely many realizations by adding an integer at one label and subtracting it at another. Complete the other factors by the obvious solution. All factors are countable, so the number of solutions in the nonunique case is exactly countably infinite.
\end{proof}

For negative $m$ the same conclusions hold with $|m|$ in the numerical formulas, by inversion of the solutions. The case $m=0$ has target the identity and a different centralizer. It is excluded throughout.

\subsection{Examples and a counting refinement}
For $m=n$ the number of roots of $T^n$ depends on whether the permutation of $T$ has a cycle sharing a prime factor with $n$. Indeed a nontrivial $g_i$ in this case is a divisor of $n$ and so is at least $p(n)$. For $m$ a larger multiple of $n$, divisibility by a shared prime ceases to be necessary.

\begin{ex}
Take one cycle of length three and let $m=6$, $n=2$. Here $q=2$ and $g=3$. The class with three singletons consists of the unique constant translation of length one in each coordinate, namely $T^3$. The other class has parts $2+1$. On the transposed labels one can use exponents $t$ and $2-t$ for any integer $t$, with exponent one on the remaining label. Thus the square roots form two classes, one infinite, although $2$ is coprime to the original cycle length.
\end{ex}

\begin{ex}
For one cycle of length six and $m=n=4$ one has $g=2$, $q=2$ and $u=2$. There is exactly one conjugacy class, the transposition class with exponent sum one. The original $T$ is a solution, and all solutions are conjugate to it. There are nonetheless infinitely many solutions. In the notation of Example~\ref{six}, their two odd offsets have sum two. Indeed the square translates by $b_0+b_1$ on each component, so the fourth power translates by $2(b_0+b_1)=4$.
\end{ex}

We can count the solutions of bounded coordinate size within each class. This count uses the identifications with the reference component chosen in Section~\ref{several}. For an integer $B\ge0$ define the Laurent polynomial
\[
                   D_B(x)=\sum_{t=-B}^{B}x^t .
\]
Write $c_s$ for the number of parts of size $s$ of an allowed partition in a factor $W_g$. Then the number of roots in this class with $\max_j |z_j|\le B$ is
\begin{equation}\label{boundedroots}
      \frac{g!}{\prod_s s^{c_s}c_s!}
              \prod_{s\in\mathcal D(n,q)}
         \left([x^{qs/n}]D_B(x)^s\right)^{c_s}.
\end{equation}
Here and below omit factors with $c_s=0$. The factorial quotient counts the permutations of the specified type, since one may arrange the $g$ labels in a list and cut it into the prescribed cycles, dividing by rotations and exchanges of equal-sized cycles. The coefficient counts choices of exponents with the required sum separately on each cycle. Formula \eqref{boundedroots} follows by independence of choices.

\begin{prop}\label{degree}
For fixed parameters and a fixed conjugacy class in $W_g$, the count \eqref{boundedroots} is eventually polynomial in $B$ of degree
\[
                         g-\sum_s c_s .
\]
For a class in the product $C_m$ the degrees add.
\end{prop}
\begin{proof}
For a fixed integer $a$ and $s\ge1$ the coefficient of $x^a$ in $D_B^s$ is
\[
 \sum_{j=0}^s(-1)^j\binom{s}{j}
       \binom{a+sB-j(2B+1)+s-1}{s-1},
\]
where a binomial coefficient is zero if the top argument is below $s-1$. This is obtained by expanding $(1-x^{2B+1})^s/(1-x)^s$ at degree $a+sB$. Each term is eventually polynomial of degree at most $s-1$, because the top argument is affine in $B$. For the lower bound, when $B\ge2|a|$ choose the first $s-1$ exponents arbitrarily in $[-B/(2s),B/(2s)]\cap\Z$. Their sum differs from $a$ by at most $B$, so the last exponent exists. This gives order at least $B^{s-1}$, including degree zero for $s=1$. Apply the result to the product in \eqref{boundedroots}.
\end{proof}

The degree measures the number of independent integral parameters in that class. Its value is unchanged by shifting the origin of any of the return coordinates. For instance, the infinite transposition class in each of the two preceding examples has degree one. The count distinguishes the different ways in which an equation can have infinitely many solutions despite finitely many conjugacy classes.

\section{Subgroups generated by independent motions}\label{partialtranslations}
There is a complementary question to the calculation of $C_m$. Fix a positive $m$ and a subgroup of its translations. Which maps preserve all these independent motions? This distinguishes subgroups that have the same rank and even the same coordinate support.

Use the decomposition into single components, one coordinate for each of the $s$ components of $M$. An element $z\in\Z^s$ defines a diffeomorphism $D_z$ by acting as $F_i^{z_j}$ on label $j$ of original cycle $i$, using the coordinates \eqref{normal}. The resulting group is the translation subgroup of $C_L$. It is free abelian of rank $s$ since every return has infinite order. Any translation subgroup arising at time $m$ can be viewed in this group \emph{after} taking the $\ell_i/g_i$ power of each of its generators in cycle $i$. Indeed that power fixes the individual components and acts by one return on each member of the residue class. These powered generators form a subgroup of finite index in the time-$m$ translation subgroup.

For $A\le\Z^s$ write $\alpha_j:A\to\Z$ for its coordinate homomorphisms. Call a label inactive if $\alpha_j=0$ and let $M_0$ be the union of the inactive components. Group the other labels into classes $B$ under the rule
\[
                 j\sim j'
      \iff i(j)=i(j')\quad\text{and}\quad
                               \alpha_j=\alpha_{j'},
\]
where $i(j)$ denotes the original cycle of label $j$.

\begin{thm}\label{simultaneous}
The common bi-Lipschitz centralizer of $\{D_z:z\in A\}$ is
\[
                   \Lip(M_0)\times\prod_B W_{|B|}.
\]
For the differentiable centralizer replace $\Lip(M_0)$ by $\Diff^1(M_0)$. The group of the empty union is taken to be trivial. If every label is active, the normalizer is the group of all translations together with those permutations within original cycles that preserve $A$ as a subgroup of $\Z^s$.
\end{thm}
\begin{proof}
A commuter $H$ sends a component $j$ to some $j'$ by a map $h$ in the reference coordinates. For every $z\in A$ it satisfies
\[
              h F_{i(j)}^{\alpha_j(z)}h^{-1}
                         = F_{i(j')}^{\alpha_{j'}(z)} .
\]
An exponent on one side vanishes precisely when the other does by infinite order. Thus inactive components map to inactive components and the restriction there is unrestricted. For active $j$, choose a nonvanishing value. Corollary~\ref{nopower} forces $i(j)=i(j')$, and applying it at each nonvanishing value forces equality of the two homomorphisms. By Theorem~\ref{allsteps} the map $h$ is a power of the common return. Conversely every such choice, with permutations within the displayed classes, commutes with every $D_z$. This proves the centralizer assertion in both categories.

If $H$ normalizes the subgroup it induces an automorphism $\theta$ of $A$. Replace the exponent $\alpha_{j'}(z)$ by $\alpha_{j'}(\theta z)$ on the right. With full activity the same argument forces $H$ to act by powers of the returns between components of the same original cycle. The equation then says exactly that the label permutation carries $z$ to $\theta z$ for every $z$. Conversely a label permutation within original cycles preserving $A$ normalizes the subgroup, as does any translation.
\end{proof}

\begin{cor}\label{finiteindex}
For a subgroup with every label active, the commensurator of $\{D_z:z\in A\}$ consists of translations and the permutations within original cycles preserving the rational span of $A$ in $\Q^s$. Its centralizer is unchanged on passing to a finite-index subgroup of $A$.
\end{cor}
\begin{proof}
On any finite-index subgroup each coordinate that was nonzero remains nonzero, and equality of two integer coordinate functions is detected on that subgroup. For commensuration apply the normalizer proof with $\theta$ an isomorphism between finite-index subgroups of $A$. The induced permutation preserves the rational span. Conversely two subgroups of $\Z^s$ with the same rational span are commensurable. To see this, express generators of each as rational combinations of generators of the other and clear the finitely many denominators. The intersection contains a positive multiple of each subgroup and hence has finite index in both.
\end{proof}

\begin{ex}
On one cycle of length four consider the two rank-two subgroups
\[
 A=\{(u,u,v,v):u,v\in\Z\},\qquad
 A'=\{(u,v,u+v,u-v):u,v\in\Z\}.
\]
Every label is active for both. The first has two pairs of identical coordinate functions, and its centralizer is $W_2\times W_2$. All four functions for $A'$ are distinct, so its centralizer is $\Z^4$. In particular the rank of a translation subgroup does not determine whether its centralizer has torsion.
\end{ex}

\section{Counting by Lipschitz bounds}\label{lipcounts}
Counting elements of a centralizer by exponents uses choices of coordinates. A geometric alternative is to bound both Lipschitz constants of the map. We show that this count has an asymptotic leading coefficient, also for the individual root classes of Section~\ref{roots}. The coefficient separates the dynamics of the returns from the finite permutation data.

For a bi-Lipschitz bijection $h$ between compact metric spaces with at least two points write
\[
  \mathcal H(h)=\log\max\{\operatorname{Lip}(h),\operatorname{Lip}(h^{-1})\}.
\]
This is nonnegative and unchanged under inversion. For composable maps it satisfies $\mathcal H(uv)\le\mathcal H(u)+\mathcal H(v)$. Hence
\[
       |\mathcal H(uhv)-\mathcal H(h)|
                     \le\mathcal H(u)+\mathcal H(v).
\]
For self-maps the number
\[
              \lambda(h)=\lim_{j\to\infty}
                       \frac{\mathcal H(h^j)}j
                   =\inf_{j\ge1}\frac{\mathcal H(h^j)}j
\]
exists by subadditivity. Indeed divide a large index into blocks of any fixed size and a bounded remainder to obtain the required upper limit. Conjugating by a fixed bi-Lipschitz map changes the numerator by a bounded quantity and preserves the limit. This also proves independence from the chosen smooth metrics. One has $\lambda(h^a)=|a|\lambda(h)$ for integers $a$.

\subsection{The rate on a cycle}
Set $\lambda_i=\lambda(F_i)$. For our generic maps $\lambda_i>0$. To check this, take a hyperbolic orbit of period $b$ for $F_i$. At its base point either the return derivative or its inverse has spectral radius $\rho>1$. On multiples $bj$ one has $\mathcal H(F_i^{bj})\ge j\log\rho$, so the limit is at least $(\log\rho)/b$.

At time $m$ let $h_i=\ell_i/g_i$ and set
\[
                         \gamma_i=\lambda_i/h_i.
\]
For the map $S_j=T^{g_i}|_{V_j}$ in Section~\ref{several} one has $\lambda(S_j)=\gamma_i$. In fact $S_j^{h_i}$ fixes every component of $V_j$ and on each acts by a conjugate of $F_i$. Since distances between different components are one, the logarithmic bound on its powers is the maximum of the bounds on the individual components. There are only finitely many of these, with identical limiting rates.

Use the source coordinates of $C_m$ from Section~\ref{several}, writing $z_{ij}$ for the exponent on the $j$th subcycle of original cycle $i$. The restriction of $H$ to that subcycle is the corresponding power of $S_0$ preceded and followed by fixed identifications. As these belong to a finite list, for every $\eta>0$ there exists a number $A_\eta$ such that
\begin{align}
   \max_{i,j}(\gamma_i-\eta)|z_{ij}|-A_\eta
      &\le\mathcal H(H)\notag\\
      &\le \max_{i,j}(\gamma_i+\eta)|z_{ij}|+A_\eta .\label{sandwich}
\end{align}
For clarity, the maximum here can be taken over whole subcycles before splitting into individual components. Each restriction is a bijection from one subcycle to another. The forward and inverse Lipschitz constants on pairs in distinct subcycles are exactly one when such pairs exist. The comparison for each restriction follows from the definition of $\lambda$, symmetry in the sign of the exponent, and a fixed error bound for the finitely many small exponents. This proves \eqref{sandwich}.

\begin{thm}\label{growth}
Let $A_m(K)$ count the maps in $C_m$ with both Lipschitz constants at most $K$. Then
\[
     A_m(K)\ \sim\
       (\log K)^{r(m)}\prod_{i=1}^k
                  g_i!\left(\frac{2h_i}{\lambda_i}\right)^{g_i}
               \qquad(K\to\infty).
\]
\end{thm}
\begin{proof}
Choose $\eta<\min_i\gamma_i$. By \eqref{sandwich}, every choice with
\[
             |z_{ij}|\le
                   \frac{\log K-A_\eta}{\gamma_i+\eta}
\]
is counted for large $K$, and every counted element satisfies
\[
             |z_{ij}|\le
                   \frac{\log K+A_\eta}{\gamma_i-\eta}.
\]
For each box there are independently $g_i!$ permutations in factor $i$. A single coordinate bounded in absolute value by $b$ has $2\lfloor b\rfloor+1$ choices. Multiply these counts, divide by $(\log K)^{\sum g_i}$, let $K$ increase, and then let $\eta$ decrease to zero. Use \eqref{ranks}.
\end{proof}

In particular the cycle data in Theorem~\ref{reconstruction} can be recovered from the growth exponents of these geometric counts. The limiting coefficients carry additional information. For a transitive component permutation both its length and the rate of its return are determined by the growth at time one and the rank sequence. The rank sequence gives $\ell$, and $A_1(K)/\log K$ tends to $2\ell/\lambda(F)$, determining $\lambda(F)$.

\subsection{Root classes}
For a positive integer $s$ let
\[
        \beta_1=1,\qquad
        \beta_s=\frac1{(s-1)!}
             \sum_{0\le j<s/2}(-1)^j\binom{s}{j}(s-2j)^{s-1}
                            \quad(s\ge2).
\]
This is the leading coefficient of the polynomial for $[x^a]D_B(x)^s$ in Proposition~\ref{degree}, for every fixed integer $a$. Indeed the terms with $2j>s$ vanish eventually, and equality $2j=s$ gives a constant, of degree less than $s-1$ when $s\ge2$. The direct lower bound in that proposition ensures $\beta_s>0$ despite the alternating signs.

\begin{cor}\label{rootgrowth}
Fix a conjugacy class $\mathcal Q$ of $n$th roots of $T^m$ with $c_{is}$ parts of size $s$ in factor $i$. Write
\[
            e_i=g_i-\sum_s c_{is},\qquad e=\sum_i e_i.
\]
The number of $H\in\mathcal Q$ with $\mathcal H(H)\le\log K$ is asymptotic to
\[
      (\log K)^e\prod_i
        \left[
          \gamma_i^{-e_i}
          \frac{g_i!}{\prod_s s^{c_{is}}c_{is}!}
          \prod_s\beta_s^{c_{is}}
        \right].
\]
\end{cor}
\begin{proof}
Use the same two boxes as in Theorem~\ref{growth}, taking the integer parts of the bounds. In factor $i$ apply \eqref{boundedroots} at its own box size. The leading coefficients just computed multiply over the cycles. Each polynomial of degree $e_i$ contributes a factor $(\gamma_i\pm\eta)^{-e_i}$ in the corresponding limit. Letting $\eta$ go to zero gives the formula, including classes of degree zero.
\end{proof}

In Example~\ref{six}, $\lambda_1=\lambda(F)$, $h_1=3$ and $g_1=2$. Thus $C_4$ has about $72(\log K)^2/\lambda(F)^2$ elements of logarithmic bound at most $\log K$. The fourth roots of $T^4$ there form the single class with $c_{1,2}=1$. Since $\beta_2=2$, their count is asymptotic to $6\log K/\lambda(F)$. Although all these roots are conjugate, the full centralizer grows one power of the logarithm faster.

\section{Limits of the classification}
The component obstruction concerns every map in the indicated strata. The return-map reduction in Section~\ref{returns} is also pointwise. From Theorem~\ref{allsteps} onward the genericity hypothesis has genuine force, even among connected maps with no extra symmetries at time one. The following algebraic comparison explains why the proof of the connected theorem requires more than abstract information about a single centralizer.

Let $A$ be a nontrivial finite abelian group admitting an automorphism $\theta$ of finite order $b>1$ with no nonzero fixed element. One example is $\Z/3\Z$ with negation. In the semidirect product $A\rtimes_\theta\Z$ let $t=(0,1)$. A direct multiplication gives
\[
           (a,j)t=(a,j+1),\qquad
           t(a,j)=(\theta a,j+1).
\]
Thus $t$ has centralizer $\cyc t$, whereas $t^b$ is central in the entire group. This example is an algebraic comparison only. For connected generic diffeomorphisms it is the dynamical estimates, including control at the intermediate times in Lemmas~\ref{bounded} and \ref{uniform}, that preclude such enlargement.

Dimension one poses a further distinction. Removing finitely many points from a circle can disconnect it, and bi-Lipschitz maps may change exponent across a fixed point. For example take a smooth orientation-preserving circle diffeomorphism $f$ with two fixed points and no others, such as the time-one map of the vector field $\sin(x)\partial_x$ on $\R/2\pi\Z$. On one closed arc between the zeros take $f$ and on the other take the identity. These definitions agree at the endpoints and give a bi-Lipschitz homeomorphism by adding length bounds on the subarcs of a shortest path. It commutes with $f$ since both arcs are invariant, but it is no power of $f$, since a nonzero power fixes no point of either open arc. This illustrates the role of dimension in Proposition~\ref{denseconclusion}. It does not affect the $C^1$ assertion at time one.

Finally, residuality in $\Diff^1$ implies no density statement in a finer topology without a further argument. The only unconditional answer here for every integer $r\ge1$ is the obstruction and reduction for components. In the connected case of dimension at least two at higher regularity, the perturbation input in Proposition~\ref{input} would have to be replaced or supplemented. The sphere in Smale's own discussion remains distinct from its disjoint double in Theorem~\ref{obstruction}.

\end{document}